\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=27mm,bottom=22mm,headheight=15pt,headsep=5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs}
\usepackage[unicode=true,colorlinks=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Trace disagreement in fixed degree},pdfauthor={Mack Grenfell},pdfsubject={AI-generated preprint. No person has checked the mathematics. No formal verification.},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newcommand{\head}[1]{\par\vspace{11pt}\noindent{\large\bfseries\color{coal}#1}\par\nobreak\vspace{5pt}\noindent\ignorespaces}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\Sset}{\mathcal S}
\newcommand{\tr}{\operatorname{tr}}

\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Trace disagreement in fixed degree\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 29 December 2026\par}
\vspace{15pt}
How often can two inequivalent irreducible representations of the same degree have different traces? In degree three the smallest possible disagreement changes from $1/18$ to $1/6$, $1/4$, $2/7$ or $1/2$ as one imposes different restrictions on the image.
\endgroup

\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Hypotheses in degree three & Least disagreement & Most agreement\\
\midrule
None beyond irreducibility and inequivalence & $1/18$ & $17/18$\\
At least one infinite projective image & $1/6$ & $5/6$\\
One projectively infinite, unrelated by twists & $1/4$ & $3/4$\\
Both primitive & $2/7$ & $5/7$\\
Both primitive, one projectively infinite & $1/2$ & $1/2$\\
\bottomrule
\end{tabular*}
\end{center}

\noindent We use two settings. In the first, take continuous complex representations of a compact group and let $\delta$ be the normalized Haar measure of trace disagreement. In the second, take continuous absolutely irreducible $\ell$-adic representations of the absolute Galois group of a number field, over a finite extension of $\Q_\ell$ and unramified outside finitely many places. Here $\delta$ is the natural density of unramified primes with unequal Frobenius traces. All comparisons are geometric, over an algebraic closure of the coefficient field. We vary the group or number field and may fix $\ell$ throughout.

An irreducible is \emph{primitive} if it admits no direct sum decomposition into two or more nonzero subspaces permuted by the group. Write $c_n$ for the infimum of $\delta$ for inequivalent primitive pairs of degree $n$ on finite groups. Martin and Walji \cite{mw} proved $c_1=1/2$, $c_2=1/4$ and $c_3=2/7$. The unrestricted finite constant $1/(2n^2)$ is due to Serre.

\head{Theorem A. The primitive spectrum}
In degree $n$ the possible values of $\delta$ for inequivalent primitive pairs coincide in the two settings. They form a closed set of rational numbers, effectively a finite set together with finitely many sequences $a-b/q$ for $q$ in arithmetic progressions. The accumulation points are described in \S4. The minimum is $c_n$ and is attained on a finite group of order at most $2n\,5^{4n^2}$. If $n>1$ and at least one projective image is infinite, the minimum is
\[
                  \min_{m\mid n,\ m<n}c_m>c_n .
\]
\head{Theorem B. A second spectrum without primitivity}
For inequivalent irreducibles of degree $n>1$, one projectively infinite, the sharp lower bound is $p/(2n^2)$, with $p$ the smallest prime divisor of $n$. If one restriction to the joint identity component is multiplicity free, the possible values strictly below $1/n$ are exactly
\[
                    \frac{1-1/Q}{n},\qquad Q=2,3,\ldots .
\]
This extra hypothesis is automatic for the projectively infinite member in prime degree. The component in the Galois case is that of the joint algebraic monodromy group. Theorem C in \S8 determines which of these values occur without a character twist in prime degree.

The main step in Theorem A is to separate the connected action from the finite multiplicity spaces. For Theorem B, the small disagreements reduce to unions of equal-size cosets in a finite group. The automorphic application in \S9 is conditional.
\newpage
\head{1. Finite pairs and relative scalars}
Let $\A_m$ be the finite-group spectrum in degree $m$, meaning the set of disagreement fractions of inequivalent primitive pairs. Write $\Sset_{a,b}$ for the fractions of elements on which \emph{at least one} of two primitive characters of degrees $a,b$ is nonzero. In $\Sset_{a,b}$ the two characters live on the same finite group and may coincide. The support of a character throughout means its nonvanishing set.

We first give a finite procedure for both sets, including the infinite sequences that may occur in $\A_m$. This extends the scalar averaging used in \cite[\S3]{mw}. The order bounds make exhaustive enumeration impractical in large degree.

\lead{A projective bound} A primitive finite subgroup of $\U(m)$ has projective order at most $J(m)=5^{2m^2}$. For a direct proof, use the operator norm and put
\[
                  e(g)=\min_{|z|=1}\|g-zI\|.
\]
If there is a nonscalar element, choose one minimizing its positive distance $e$. Two conjugates $g,h$ of this element satisfy
\[
 \|[g,h]-I\|=\|gh-hg\|\le 2e^2 ,
\]
by subtracting scalars inside the additive commutator. If $e<1/2$, minimality makes $[g,h]$ scalar. The trace of $g$ is nonzero since $g$ is within $1/2$ of a scalar unitary. Taking traces of a scalar multiple of $g$ conjugate to $g$ now forces that scalar to be one. Thus the conjugates generate an abelian normal subgroup. Its joint eigenspaces are permuted, so primitivity makes it scalar, a contradiction.

Choose one representative per projective class. They are separated by at least $1/2$, so open balls of radius $1/4$ about them are disjoint inside a ball of radius $5/4$ in the real $2m^2$-dimensional matrix space. Comparing volumes proves the bound. This is the usual Jordan commutator argument \cite{tao}. Much sharper estimates are known \cite{collins}.

\lead{Finite supports} Unitarize each representation. For degrees $a,b$ take the joint projective image $P\subset\PU(a)\times\PU(b)$ and its full preimage $L$ in $\SU(a)\times\SU(b)$. Then
\[
                  |L|=ab|P|\le abJ(a)J(b).
\]
Its two projections are primitive, since invariant subspaces and systems of blocks depend only on the projective action. Support fractions also depend only on that action. Thus $\Sset_{a,b}$ is obtained by considering groups up to this bound.

\lead{Disagreement} For $a=b=m$ let $A,B$ be the two projections of $L$. If $V,W$ are the original representations of the finite group $G$, pull them back to the fibre product of $G$ and $L$ over $P$. On $(g,x)$ in this product we have
\[
              V(g)=u A(x),\qquad W(g)=v B(x)
\]
for scalar characters $u,v$ of the fibre product. Map this product to $L\times\U(1)$ by $(g,x)\mapsto (x,v/u)$. The kernel of projection of its image to $L$ is $\mu_q$, the group of $q$-th roots of unity, for some $q\ge1$. The $q$-th power of the second coordinate therefore descends to a character $\psi$ of $L$. Each fibre consists of all $q$ solutions of $\lambda^q=\psi(x)$.

Conversely, for any finite group $L$ with primitive pair $A,B$ of degree $m$, any character $\psi:L\to\U(1)$ and any integer $q\ge1$, take the finite group
\[
         E=\{(x,\lambda)\in L\times\U(1):\lambda^q=\psi(x)\}.
\]
The representations $A(x)$ and $\lambda B(x)$ of $E$ are primitive. For uniform $x\in L$ put
\begin{align*}
 a &= \Pr\big(\tr A(x)\ne0\ \text{or}\ \tr B(x)\ne0\big),\\
 b_q &= \Pr\big(\tr A(x)\tr B(x)\ne0,\
                (\tr A(x)/\tr B(x))^q=\psi(x)\big).
\end{align*}
Counting equality in each fibre gives precisely
\begin{equation}\label{eq:scalars}
                        \delta=a-b_q/q .
\end{equation}
In the forward construction uniform measures push forward to uniform measures, and removing the common scalar $u$ preserves trace equality. Hence the positive values of \eqref{eq:scalars}, over groups of order at most $m^2J(m)^2$ and all the indicated data, are exactly $\A_m$. A zero value just means equivalence.

If a trace ratio contributes to $b_q$ it is a root of unity in $\Q(\zeta_{|L|})$. Such roots have order dividing $2|L|$, by the degree formula for cyclotomic fields. Thus $b_q$ is periodic modulo $2|L|$. Every step is effective by enumeration of finite groups and ordinary character tables. Primitivity can be tested by inducing irreducible characters of every proper subgroup, since the stabilizer of one block acts irreducibly on it and induction recovers the whole representation. Conversely proper induction gives a system of blocks.

\lead{Limits} The accumulation points of $\A_m$ are exactly $\Sset_{m,m}$. The inclusion in this finite set follows from \eqref{eq:scalars}. Conversely for a given pair realizing $a\in\Sset_{m,m}$ choose $\psi=1$ and let $q$ grow through multiples of $2|L|$. Then $b_q$ is constant and positive, since the identity contributes. The resulting distinct values approach $a$.

\head{2. The minimum and its behaviour under divisibility}
Schur orthogonality gives $\delta\ge 1/(2m^2)$ by comparing the mean square $2$ of the trace difference with its pointwise bound $4m^2$ for the square. The sets $\A_m$ are nonempty by the constructions below and twisting by an independent sign. Indeed, if $T$ is primitive of degree $m$ with support fraction $s$, its pullback to the direct product with $C_2$ and its twist by the nontrivial character of $C_2$ are primitive and inequivalent. Consequently
\begin{equation}\label{eq:sign}
                            s\ge 2c_m .
\end{equation}
For $q\ge3$, \eqref{eq:scalars} gives $\delta\ge (1-1/q)a\ge4c_m/3$. Thus near the infimum only $q\le2$ matters.

To sharpen the order bound, let $R$ be the original joint image in $\U(m)^2$. Project first to $P$ and let $k$ be the order of the scalar ratio on the kernel. On the fibre product used above, elements over $1\in L$ come precisely from this kernel, so $k=q$. Modulo the common scalar circle the image of $R$ has order $q|P|$. Adjoin the common scalar circle to $R$ and impose determinant one on the first matrix. This gives a group of order $mq|P|$, since each common scalar orbit meets the determinant condition in $m$ points. Trace equality is constant on these orbits, as are the projective actions. This proves attainment and the stated bound $2mJ(m)^2$ for a minimizing pair.

\lead{Strict divisibility} We claim that
\begin{equation}\label{eq:strict}
                      c_{md}<c_m\qquad(d>1).
\end{equation}
For every $d>1$ there is a finite group $B$ with a primitive representation $T$ of degree $d$ whose trace vanishes somewhere and whose support generates $B$.

For $d\ge4$ take the deleted permutation representation of the alternating group $A_{d+1}$. Double transitivity gives irreducibility. A nontrivial block system would give a nontrivial action on at most $d$ letters, impossible by simplicity and order. The character counts fixed letters minus one. It vanishes on an element fixing just one letter, obtained from a $d$-cycle for odd $d$ or disjoint cycles of lengths $2,d-2$ for even $d$. Its support contains all three-cycles.

For $d=3$ use the rotation action of the icosahedral group $A_5$. An invariant complex line would be fixed pointwise by perfectness, and there is no common fixed vector. This proves irreducibility, and the same order argument gives primitivity. The trace vanishes on rotations of order three and is nonzero on half-turns, which generate by simplicity. For $d=2$ take the preimage of this group in $\SU(2)$. Its nonabelian projective image rules out two invariant lines, and the centre acts trivially on any pair of permuted lines. Such a permutation action would thus factor through $A_5$ and be trivial. Lifts of half-turns have trace zero. The support contains the centre and lifts of rotations of order three, hence generates the group.

If $V$ is primitive on a finite group $A$, the exterior tensor product $V\boxtimes T$ on $A\times B$ is primitive. Indeed it is irreducible. If induced from a proper subgroup $D$, both projections of $D$ must be surjective. Otherwise, say $D\subset P\times B$ with $P<A$, induction in stages first gives an irreducible representation of $P\times B$. It must be $Y\boxtimes T$ by restriction to $B$, forcing $V=\Ind_P^A Y$ up to equivalence. The other projection is handled the same way.

Now $N=\{b:(1,b)\in D\}$ is normal in $B$ by surjectivity. For $b\notin N$ no conjugate of $(1,b)$ lies in $D$, so the induced trace is zero there. Hence the support of $T$ lies in $N$, giving $N=B$ and $D=A\times B$, a contradiction. Tensoring both members of a minimizing pair with $T$ preserves inequivalence and multiplies $\delta$ by its support fraction, strictly less than one. This proves \eqref{eq:strict}.

\head{3. What a connected component detects}
For a compact pair $V,W$ of degree $n$ replace the original group by the joint image $K\subset\U(n)^2$. This is a compact Lie group. Put $H=K^\circ$ and $F=K/H$. The isotypic summands of $V|_H$ are permuted transitively, so for a set $I$ of size $r$,
\begin{equation}\label{eq:orbit}
             V|_H=\bigoplus_{i\in I} U_i\otimes\C^m,\qquad
             \dim U_i=d,\qquad n=rdm ,
\end{equation}
with the $U_i$ pairwise inequivalent. In particular the projective image of $V$ is infinite exactly when $rd>1$. Indeed, a connected group with finite projective image acts by scalars, and the converse follows from finiteness of $F$.

Choose representatives $s_f$ for $f\in F$, with $s_1=1$. Only types fixed by $f$ contribute to the trace on $s_fH$. For each such $i$ choose a unitary $A_{i,f}$ implementing conjugation by $s_f$ on $U_i$. By Schur's lemma, for unitary $m$-by-$m$ matrices $B_{i,f}$,
\begin{equation}\label{eq:comp}
 \tr V(s_f h)=\sum_{i:\,fi=i}
           \tr\big(A_{i,f}U_i(h)\big)\,\tr B_{i,f}.
\end{equation}
Indeed on the $i$-th summand the matrix of $V(s_f)$ is $A_{i,f}\otimes B_{i,f}$. Take identity matrices at $f=1$. For fixed $i$, the $B_{i,f}$ give a projective representation of the stabilizer $F_i$. In multiplying two representatives, the correction in $H$ acts on the first factor alone. Equality of the two resulting simple tensors therefore determines the second factor up to scalar.

If $V|_H$ and $W|_H$ share a type, the two orbits coincide, and their multiplicities agree by dimension. Choose the same models $U_i$ and the same $A_{i,f}$ in both formulas. The projective multipliers on $F_i$ then coincide, since the scalar correction is determined by the first factor. If the restrictions share no type, all the first factors for $V$ are inequivalent to those for $W$.

The functions $h\mapsto\tr(A_{i,f}U_i(h))$ for inequivalent types are orthogonal, each of squared norm $\tr(A_{i,f}A_{i,f}^*)/d=1$. Thus equality of traces on a whole component is exactly equality of all the corresponding coefficients, taking a missing coefficient as zero. Every nonzero real analytic function on a connected Lie group has a Haar-null zero set \cite{mit}. Applying this to the squared modulus of the difference shows that $\delta$ equals the fraction of components where the coefficients differ.

\head{4. The primitive reduction}
For primitive $V,W$ write $\D_n$ for the compact spectrum of inequivalent pairs. We prove the precise formula
\begin{equation}\label{eq:master}
 \boxed{\displaystyle
 \D_n=\bigcup_{m\mid n}\A_m\ \cup\
       \bigcup_{a\mid n,\, b\mid n}\Sset_{a,b}.}
\end{equation}
Primitivity forces $r=1$ for each member of the pair. On the multiplicity space the projective representation of $F$ is irreducible and primitive. Any invariant subspace or system of blocks there would give one for $K$ after tensoring with the connected factor.

For clarity, a projective system $B_f$ in degree $m$ gives an ordinary finite representation as follows. Scale $B_f$ by $u_f\in\U(1)$ to get $C_f=u_f B_f$ of determinant one, with $u_1=1$. Its multiplier $\alpha$ takes values in $\mu_m$. Use the group on $\mu_m\times F$ with product
\[
             (z,f)(w,g)=(zw\alpha(f,g),fg)
\]
and representation $(z,f)\mapsto z C_f$. Associativity follows from the multiplier identity.

In the common-type case use the same $u_f$ for the second system. Its multiplier agrees, so the two systems lift to the same group, even if the second determinants are nontrivial. An intertwiner for the lifts would intertwine $V,W$ after tensoring with the identity. Thus they are inequivalent, and \eqref{eq:comp} gives exactly their finite disagreement in $\A_m$. For disjoint types, lift separately and pull back to the fibre product over $F$. The two zero sets retain their joint distribution since this finite group maps uniformly onto $F$. By \eqref{eq:comp} we get a value in $\Sset_{a,b}$ for the two multiplicities $a,b$.

Conversely take the direct product of a finite group and $\U(2)$. To a primitive finite representation of degree $m\mid n$ attach the connected factor
\[
                         R_{n/m}=\Sym^{n/m-1}(\C^2)
\]
by exterior tensor product. This remains primitive. Every block would be preserved by the connected group and hence would be its irreducible space tensored with a subspace of the finite factor. Irreducibility follows by the same argument. For $\A_m$ use equal connected factors. For $\Sset_{a,b}$ use the corresponding distinct dimensions, or, if $a=b$, twist one connected factor by the determinant to make the types distinct. Formula \eqref{eq:comp} recovers exactly the indicated values.

Since the support sets are finite, \S1 and \eqref{eq:master} identify the accumulation points of $\D_n$ as
\[
                           \bigcup_{m\mid n}\Sset_{m,m}.
\]
Every one occurs in $\D_n$, proving closedness. Equations \eqref{eq:sign} and \eqref{eq:strict} give the minimum $c_n$. If one projective image is infinite, its multiplicity is a proper divisor by \eqref{eq:orbit}. In the disjoint case its support alone already has fraction at least twice the corresponding $c_m$. Equal connected factors realize every $\A_m$ for proper $m\mid n$ with infinite projective image. This proves the improved minimum.

\lead{Prime degrees} More generally, if one restriction to $H$ is irreducible, either $\delta=1$ or $W$ is a twist of $V$ by a character of finite order $q\ge2$ and $\delta=1-1/q$. In the disjoint case the coefficient on that side is nonzero on every component. In the other case the two one-dimensional multiplicity systems have a genuine character as ratio. This applies in prime degree whenever one member is primitive with infinite projective image.

\head{5. Irreducible pairs and the small values}
We now drop primitivity. For the data of $V$ in \eqref{eq:orbit}, the squared $L^2(H)$ norm of its trace on any component is at most $rm^2$ by \eqref{eq:comp}. If the restrictions share a type, the corresponding bound for the difference is $4rm^2$. The global mean square of the difference is two. For disjoint types, every component on which the first trace is nonzero as a function supports the difference, and the first trace has global mean square one. Hence
\begin{equation}\label{eq:lower}
 \delta\ge
 \begin{cases}
  1/(2rm^2)&\text{for a common type},\\
  1/(rm^2)&\text{for disjoint types}.
 \end{cases}
\end{equation}
For projectively infinite $V$ we have $rd>1$, so $rd^2\ge p$. Since $1/(rm^2)=rd^2/n^2$, this proves both the general bound and its doubled version in the disjoint case.

Suppose now that $m=1$ and $\delta<1/n$. Equation \eqref{eq:lower} forces a common type and $r=n$, since a proper divisor is at most $n/2$. Thus the types are distinct lines. We first isolate a counting fact for use in this case.

\lead{Lemma on coset unions} Let $\mathcal C$ be a nonempty finite family of left cosets of subgroups of a finite group, all of size $s$. If their union has size less than $2s$, its size is
\[
                          s(2-1/k)
\]
for some positive integer $k$. If a smallest subfamily giving the union has $t\ge3$ members, then $k=2^{t-1}$.

\begin{proof}
Keep only such a smallest subfamily. Every member has a point outside all the others. Normalize sizes by $s$. Every pair intersects, since disjointness would give size two. A nonempty intersection of two left cosets is a left coset of the intersection of their subgroups. Its normalized size is $1/j$ where $j\ge2$ is the index in either subgroup. For $t=1$ use $k=1$, and for $t=2$ take $k=j$ with no restriction on this index.

In a triple the three reciprocal indices must sum to more than one by inclusion-exclusion. Thus in increasing order the indices are $(2,2,j)$ or $(2,3,j)$ with $3\le j\le5$ in the latter case. For $(2,3,j)$, identify the member incident with indices two and three with its underlying group by translation. The two intersections inside it are cosets of subgroups of coprime indices two and three. Their common subgroup has index six, since its index is divisible by both and at most their product. Every pair of such cosets intersects, as the map to the product of the two coset spaces is then bijective. The triple intersection has size $1/6$, giving union size at least $3-1/2-1/3-1/3+1/6=2$.

For $(2,2,j)$ the two half-cosets inside the middle member cannot be disjoint, since they would cover it. If equal they force $j=2$. Otherwise their intersection has size $1/4$ by distinctness of the index-two subgroups. Its index in the third pair intersection is $4/j$, an integer. Thus $j=2$ or $4$, and $4$ would give union size two. All pair indices are therefore two whenever $t\ge3$.

Now order the members arbitrarily. Inside member $i$ the part outside the preceding $i-1$ is an intersection of complements of half-cosets. Each complement is itself a coset of the same index-two subgroup. These subgroups are normal, so their intersection has index a power of two at most $2^{i-1}$, by mapping to the product of the order-two quotients. The new part is nonempty, hence has normalized size $2^{-e}$ for $e\le i-1$. Starting with one, each increment must be exactly $2^{1-i}$, since the next larger possibility would bring the running total to at least two. Summing proves the lemma.
\end{proof}

\lead{The low spectrum} On the stabilizer $F_i$ of the $i$-th line the two one-dimensional multiplicity systems have ratio a character $\psi_i$. Equivalently, take the ratio of the two actions on the line over the preimage of $F_i$ in $K$. This is trivial on $H$. The characters are conjugate under transport of lines, so all have the same order $q$. If $q=1$, the coefficients in \eqref{eq:comp} always agree, contrary to inequivalence. By the same formula the bad components form the union
\begin{equation}\label{eq:union}
                   \bigcup_{i\in I} \big(F_i\setminus\ker\psi_i\big),
             \qquad |F_i|=M=|F|/n .
\end{equation}
If all stabilizers coincide this union is their common group minus the intersection of the kernels. Calling the index of that intersection $Q$ gives $\delta=(1-1/Q)/n$.

When $q\ge3$ distinct stabilizers cannot occur. Indeed, on $F_i\cap F_j$ the order of the restricted $\psi_i$ is at most $q$. Thus the two bad sets overlap in at most $(1-1/q)M/2$ elements when the stabilizers differ. Their union then has size at least $3(1-1/q)M/2\ge M$. When $q=2$ the sets in \eqref{eq:union} are cosets of size $M/2$. The lemma gives precisely the required form with $Q=2k$. This proves necessity.

\lead{Sharp compact examples} Let $T_r$ denote the natural monomial representation of $\U(1)^r\rtimes C_r$, with cyclic permutation of the coordinates. Its $r$ distinct torus weights are transitive, so it is irreducible. Its trace is zero off the torus and nonzero almost everywhere on the torus. For $r=n$, compare it with its twist by an independent character of order $Q$ on a direct factor $C_Q$. The resulting disagreement is $(1-1/Q)/n$.

For the general bound put $m=n/p$. Let $B_m$ be the finite matrix group generated by the cyclic shift of $m$ coordinates, the diagonal matrix
$\operatorname{diag}(1,\zeta,\ldots,\zeta^{m-1})$ for a primitive $m$-th root $\zeta$, and $\zeta I$. Use the trivial group for $m=1$. Its defining representation $Y$ is irreducible by distinct diagonal weights and cyclic transitivity. Every element has a unique expression as a scalar power times a shift power times a diagonal power, with all three exponents modulo $m$. Nonzero trace requires the shift power and then the diagonal power to be trivial. Thus its support fraction is $1/m^2$. This is the finite construction underlying Serre's examples \cite[\S2.2]{mw}.

Tensor $T_p$ externally with $Y$ and compare with an independent quadratic twist. This gives $1/(2pm^2)=p/(2n^2)$. Instead, replace the torus weights by their squares in the second member, keeping the permutation and $Y$. The restrictions are disjoint and the union of the two supports has measure $1/(pm^2)$. The same construction without $T_p$, taking $m=n$ and a sign twist, gives the unrestricted finite minimum in the opening table.

\head{6. From components to primes}
Let $\rho_1,\rho_2$ satisfy the Galois hypotheses on the first page. Let $G$ be the Zariski closure of their joint image in $\GL_n\times\GL_n$ over an algebraic closure of the coefficient field. By the algebraic Chebotarev theorem of Rajan \cite{raj,kpr}, the natural density of equal Frobenius traces is the fraction of geometric components of $G$ contained in
\[
               \{(x,y):\tr x=\tr y\}.
\]
This closed condition is invariant under conjugation in the ambient product. One may enlarge the coefficient field to define every component.

The group $G$ is reductive. Its connected unipotent radical fixes a nonzero vector in each irreducible representation, hence by normality every vector in both. Together these representations are faithful. Transport the algebraic data to $\C$ by a field isomorphism and use a maximal compact subgroup $K$ of the complex reductive group. We use the standard compact form theorem, also for disconnected groups \cite{compact}. It identifies component groups and makes $K^\circ$ Zariski dense in $G^\circ$, hence makes each compact component dense in its algebraic counterpart in the Zariski topology.

Consequently Haar disagreement on $K$ equals the density of unequal traces, by the analytic zero-set argument of \S3. Irreducibility, equivalence, multiplicities on the connected group, and primitivity are preserved. Indeed a proposed invariant subspace, intertwiner or finite permuted family of subspaces imposes Zariski closed conditions. The same holds for containment of a projective image in a given finite set. These observations prove all the upper restrictions on Galois spectra. No analytic equidistribution of $\ell$-adic matrices in a compact real form is needed.

\lead{Realizing finite groups} We give the constructions over varying number fields, with $\ell$ fixed. Any finite group $D$ occurs as the Galois group of $M/F$ with $M$ totally real and $\ell$ completely split in $M$. Embed $D$ in $S_N$ for $N\ge3$. Take a monic integer polynomial of degree $N$ with squarefree reductions of factor degrees
\[
                  (N),\qquad(N-1,1),\qquad(2,1,\ldots,1)
\]
at three distinct sufficiently large primes other than $\ell$. Require it also to be sufficiently close $\ell$-adically to a polynomial with $N$ distinct integral roots. Hensel's lemma ensures complete splitting over $\Q_\ell$, even for $N>\ell$ by choosing sufficiently high precision.

These are congruences on the lower coefficients, satisfiable by the Chinese remainder theorem. Within the chosen classes, take coefficients at bounded distance from those of $\prod_{j=1}^N(X-jT)$ for a large integer $T$. After scaling $X=Tx$ and dividing by $T^N$, the polynomial approaches $\prod_j(x-j)$, so all roots are real and distinct. The cycle types give transitivity, then double transitivity by the $(N-1)$-cycle, then all transpositions. Thus the splitting field $M$ has group $S_N$ and $F=M^D$ works. Finite complex representations have algebraic models and may be transported to a finite extension of $\Q_\ell$.

\lead{All primitive values} Realize the finite group from \eqref{eq:master} as above. Use the $\ell$-adic Tate module of a non-CM elliptic curve over $\Q$, restricted to $G_F=\Gal(\overline F/F)$ and extended to the coefficient field. By Serre's open image theorem \cite{serre}, its image over $M$ is open in $\GL_2(\Z_\ell)$ and hence Zariski dense in $\GL_2$. On every coset of $G_M$ it is still Zariski dense by translation. Thus the joint algebraic image with the finite quotient has closure $\GL_2\times D$, even if $M$ meets the torsion field. Taking symmetric powers and determinant twists exactly as in \S4 realizes every value of \eqref{eq:master}, including the improved minimum. Chebotarev can be applied to the joint image before taking these algebraic representations.

\head{7. Realizing the small values arithmetically}
We construct the monomial factor above any finite auxiliary group $B$. Start with the totally real construction for $D=C_r\times B$. Adjoin to both fields an imaginary quadratic field split at $\ell$, for instance $\Q(\sqrt{1-8\ell})$. The defining radicand is a square in $\Q_\ell$ by Hensel's lemma for odd $\ell$ and the unit square criterion for $\ell=2$. Keep the names $M,F$ for the two composita. The group is unchanged by total reality. Put $L=M^B$. Then $L/F$ is cyclic of degree $r$, and $L$ is a CM field with conjugation $c$ commuting with this cyclic action. All these fields are completely split at $\ell$.

Choose an embedding $\iota:L\hookrightarrow\Q_\ell$. Its $r$ translates under $\Gal(L/F)$ and the $r$ conjugates of these translates are distinct, since the cyclic action fixes the imaginary quadratic field. Let $h$ be the class number of $L$ and $w$ the number of roots of unity in $L$. For a fractional ideal $\mathfrak a$ prime to $\ell$, write $\mathfrak a^h=(\alpha)$ and set
\[
             \chi(\mathfrak a)=
                  \iota\big((\alpha/c(\alpha))^w\big)\in\Z_\ell^\times .
\]
If $u$ is a unit, $u/c(u)$ is a root of unity by Kronecker's theorem, since every conjugate has modulus one. Hence the formula is well defined and multiplicative. On a principal ideal $(x)$ it gives $\iota(x/c(x))^{hw}$. Modulo $\ell^j$ this kills principal ray relations of modulus $\ell^j\mathcal O_L$. The compatible ray class characters therefore give by global class field theory a continuous $\ell$-adic character of $G_L$, unramified away from $\ell$.

The $r$ conjugate characters of $G_L$ have joint image containing an open subgroup of $(\Z_\ell^\times)^r$. Indeed, in the ray class groups principal ideals $(x)$ realize independently arbitrary unit residues of $x$ at the $r$ chosen primes and residue one at their conjugates and at every other prime above $\ell$ by the Chinese remainder theorem. Their character values give every tuple of $hw$-th powers modulo $\ell^j$. Passing to all $j$ by compactness proves the claim, as fixed positive powers of the local unit group have finite index. The same joint image on $G_M$ has finite index in this image and is still Zariski dense in the split torus.

Now $\Ind_{G_L}^{G_F}\chi$ restricts on $G_M$ to these $r$ characters, and on its weight lines $G_F$ acts by the prescribed cyclic permutations, with scalar entries. Together with the auxiliary quotient $B$ its Zariski closure is
\[
                  \big(\mathbb G_m^r\rtimes C_r\big)\times B .
\]
Indeed it contains the full diagonal torus over the identity, and each element of $C_r\times B$ is represented. Translation fills the whole corresponding coset. For the squared weights use $\chi^2$, whose induced matrices in the same coset bases have the same permutation and squared nonzero entries. The joint torus then acts with the two disjoint weight sets.

Taking $r=n$ and $B=C_Q$ realizes every small value of Theorem B. Taking $r=p$ with $B=B_m\times C_2$ or $B=B_m$ realizes respectively the two sharp general bounds in \S5.

\lead{The case of degree three} The two conjugate degree-three characters of $\mathrm{PSL}_2(7)$ in \cite{mw} differ exactly on the $48$ elements of order seven out of $168$. Every power of any other element also has equal traces. Newton's identities give identical characteristic polynomials there. Consequently the $5/7$ agreement ceiling for primitive degree-three Galois pairs is sharp even for characteristic polynomials.

\head{8. Pairs unrelated by twists in prime degree}
The low spectrum has an additional arithmetic restriction once character twists are excluded. Here a twist means multiplication by a continuous one-dimensional character, over the algebraic closure in the Galois setting.

\lead{Theorem C} Let $n$ be prime. For irreducible pairs of degree $n$ with one infinite projective image, unrelated by twists, the values below $1/n$ are exactly
\[
 \delta=\frac{1-1/Q}{n},\qquad
 n^2\mid Q\quad\text{or}\quad l^{\operatorname{ord}_n(l)}\mid Q
       \ \text{for some prime }l\ne n .
\]
Here $\operatorname{ord}_n(l)$ is the multiplicative order of $l$ modulo $n$. This holds in both settings of Theorem A. In particular the minimum for $n=3$ is $1/4$, attained at $Q=4$.

\lead{The action on lines} We first work with the compact pair. In the notation of \S5, for $\delta<1/n$ there are $n$ lines. We show that the stabilizers $F_i$ coincide. If they do not, they are pairwise distinct, since equality partitions a transitive set of prime cardinality into equal parts. This is impossible for $n=2$, so assume $n$ odd. By \S5 the ratio characters have order two.

Write $A_i=F_i\setminus\ker\psi_i$ and $s=|F_i|/2$. The intersection $A_i\cap A_j$ has size at most $|F_i\cap F_j|/2$ by restricting $\psi_i$. Hence for fixed $i$,
\[
 \sum_j |A_i\cap A_j|
 \le s\sum_j [F_i:F_i\cap F_j]^{-1}=sR ,
\]
where $R$ is the number of $F_i$-orbits on the lines. By transitivity $R$ is independent of $i$. Cauchy's inequality applied to the sum of the indicators gives
\[
 (ns)^2\le \left|\bigcup_i A_i\right|\sum_{i,j}|A_i\cap A_j|
 <2s\cdot nsR .
\]
Thus $R>n/2$. Only $i$ is fixed by $F_i$, since the stabilizers have equal size and are distinct. It follows that every other orbit has size two.

Choose one such orbit and transport this pair of targets equivariantly to each source line. This is well defined since the chosen pair is invariant under the stabilizer. The permutation image contains an $n$-cycle by Cauchy's theorem. Label the lines by $\Z/n$ along this cycle. The target pairs then have the form $\{j+a,j+b\}$ with $a\ne b$. As unordered edges they form a single cycle since $b-a$ generates $\Z/n$. The image preserves this cycle, contains all rotations and is not regular, hence is the full dihedral group. For the action kernel $D$ we now have $|D|=s$ and $F_i\cap F_j=D$ for $i\ne j$. If the ratios are trivial on $D$, all $A_i$ are disjoint. Otherwise each has $s/2$ elements outside $D$, disjoint across $i$, and the union has at least $s/2$ more inside $D$. Either conclusion contradicts size less than $2s$.

\lead{The twist criterion} Write $D$ for the common stabilizer. The quotient $F/D$ acts regularly and is cyclic of order $n$. Put
\[
 A=D/\bigcap_i\ker\psi_i .
\]
This finite abelian group has order $Q$ by \eqref{eq:union}. The cyclic quotient acts on its character group $\widehat A$, generated by the orbit of $\psi_1$ since their common kernel in $A$ is trivial.

The pair is related by a twist exactly when this action is trivial. Indeed an invariant $\psi_1$ extends to $F$. For a lift $y$ of a generator, assign any $n$-th root of $\psi_1(y^n)$ to $y$. Invariance and the relation on $y^n$ make this an extension. Twisting by this extension identifies the two line characters on the preimage of $D$ and hence their induced representations. Conversely any twist is trivial on the joint kernel, so it descends to the joint image. A twist relating the pair must preserve their common set of connected weights by translation. The character group of a connected compact group has no torsion, so a translation preserving a finite nonempty set is trivial. The twist descends to $F$ and the line ratios are all equal.

The criterion transfers to the Galois setting of \S6. If a twist exists there, fix the intertwiner and form the matrix ratio of the conjugated first and second representations on the joint algebraic image. Being scalar is a closed condition. The ratio therefore defines an algebraic character on the joint closure, whose restriction to the compact form is a twist. Conversely the extension just constructed factors through the finite component group and pulls back to the Galois group. Equivalence after twisting follows by Zariski density.

\lead{Allowed orders} For a non-twist pair, some primary part of $\widehat A$ admits an automorphism of order $n$. If it is the $n$-part, its order must be at least $n^2$. On an $l$-part $B$ with $l\ne n$ the action remains nontrivial on $B/lB$. Indeed the kernel on this quotient is an $l$-group, as seen by filtering automorphisms by congruence to the identity modulo $l^jB$. Successive quotients embed additively into $\operatorname{Hom}(B,l^j B/l^{j+1}B)$ for $j\ge1$. A nontrivial eigenvalue over $\overline{\mathbb F}_l$ has order $n$, and its conjugates force dimension at least $\operatorname{ord}_n(l)$. This proves necessity.

Conversely, if $n^2\mid Q$, take $\widehat A$ cyclic of order $Q$. Act on its $n$-part of order $n^a$ by multiplication by $1+n^{a-1}$ and trivially elsewhere. A generator has orbit generating the group. For the other divisibility condition put $d=\operatorname{ord}_n(l)$ and use
\[
 \widehat A=(\mathbb F_{l^d},+)\times C_{Q/l^d}.
\]
Act by a primitive $n$-th root in the field and trivially on the cyclic factor. The orbit of $(1,g)$, with $g$ a cyclic generator, generates the product. Differences of adjacent orbit elements already span the field factor since the root has degree $d$ and differs from one.

\lead{Realization} Let $\theta$ be the chosen orbit generator. Use the dual action on $A$ and take
\[
                 (\U(1)^n\times A)\rtimes C_n
\]
with cyclic permutation on the torus. Induce from the normal subgroup first one coordinate character of the torus and then that character times $\theta$. The distinct connected weights are transitive, proving irreducibility. The line ratios have trivial common kernel on $A$ and are not all equal. This gives the asserted disagreement and excludes a twist.

For the Galois construction replace $C_r\times B$ in \S7 by $A\rtimes C_n$, with $L=M^A$ after the same imaginary quadratic base change. Only the cyclic action on $L/F$ and complete splitting at $\ell$ were used to make the conjugates of $\chi$ independent. Their joint image on $G_M$ remains Zariski dense in the torus. Induce $\chi$ and $\chi\theta$ from $G_L$, using $G_L/G_M=A$ for $\theta$. Above $G_M$ the two matrices run densely through the same diagonal torus. Elements outside $G_L$ have a nonidentity permutation, and each nonidentity element of $A$ is detected by a line ratio, so the component quotient is exactly $A\rtimes C_n$. On the connected torus the weight lines are the same. On $G_L$ their ratios are exactly the conjugates of $\theta$, and outside $G_L$ both traces vanish by the regular permutation. The component count and twist test therefore give the same conclusion. This proves Theorem C.\hfill$\square$

\newpage\head{9. A conditional automorphic consequence}
Martin and Walji \cite[after Corollary 1.6]{mw} suggest that agreement of local factors on a set of density greater than $5/7$ forces equality for cuspidal representations of $\GL_3$ not induced from characters. Walji \cite{walji} studies the analogous question for traces. For comparison, Mattioni \cite{mattioni} studies the automorphic degree-two spectrum below $1/4$. Theorem B in degree two concerns the interval $[1/4,1/2)$ when one projective image is infinite.

Fix a number field and a pair of unitary cuspidal representations of $\GL_n$. Assume the following two assertions.
\begin{enumerate}
\item After removing imaginary powers of the norm, the normalized pair has a common compact parameter group with irreducible unitary representations $V,W$. Inequivalent normalized forms give inequivalent parameters. At all but finitely many places their Satake classes come from common classes $g_v$, equidistributed for continuous class functions with natural prime counting.
\item A permuted system of blocks in a parameter yields automorphic induction from the number field corresponding to the block stabilizer, of degree the number of blocks. Norm twists preserve this induction property.
\end{enumerate}
Under these hypotheses the trace disagreement of two distinct unitary cuspidal representations admitting no proper automorphic induction belongs to $\D_n$. In degree three with neither form induced from a character, the agreement density is at most $5/7$, or at most $1/2$ if one parameter is projectively infinite. These are also upper density bounds for agreement of full local factors.

\begin{proof}
The second assumption makes the parameters primitive. In degree three the only possible block system consists of three lines, so its induction would be from a character of a cubic field. Pass to the compact joint image. For equal normalizing twists the trace equality set has Haar-null boundary by \S3, so equidistribution gives the claim.

For unequal twists we compare $\tr V(g_v)$ with $(Nv)^{it}\tr W(g_v)$ for some nonzero real $t$, where $Nv$ is the absolute norm. For $Nv\le X$ the empirical measures of the pairs of conjugacy classes and $u=Nv/X$ converge to the product of the Haar class distribution and uniform measure on $[0,1]$. Test a continuous class function times the indicator of $[0,y]$ and use equidistribution at $yX$ and the prime ideal theorem. Step approximation then suffices.

Pass from any subsequence to one with $X^{it}\to z$. On $u\ge\eta>0$ the limiting equality is
\[
                     \tr V(g)=z u^{it}\tr W(g).
\]
For fixed $g$ the solutions have measure zero unless both traces vanish, since the phase has finitely many preimages of a point on this interval. The moving equality sets eventually lie inside each closed $\epsilon$-sublevel set of the absolute difference in the display, by uniform convergence on $u\ge\eta$. Weak convergence bounds their upper limiting measure by that of each sublevel set. Send $\epsilon$ and then $\eta$ to zero. Fubini gives an upper bound of the measure of simultaneous vanishing. This event itself has null boundary and always gives equality, so the bound is attained along every subsequence.

Disagreement is therefore the union of the two supports. Its measure belongs to $\D_n$ by replacing $K$ by $K\times\U(1)$ and multiplying $W$ by the circle character. This pair is primitive and inequivalent even if the normalized forms coincide, and has the required disagreement by Fubini. Projective infinitude is unchanged. Finally equality of local factors implies equality of traces.
\end{proof}

The two parameter assertions are assumptions in this section. None of the finite, compact or Galois results uses them. An automorphic sharpness claim would also require realizations preserving primitivity.

\begingroup
\small
\renewcommand{\refname}{\large\color{coal}References}

\endgroup
\smallskip
\noindent{\footnotesize\color{slate}AI-generated preprint by OpenAI Codex. The accompanying code checks finite examples. No person has checked the mathematics. No formal verification.}
\end{document}